\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype,tabularx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\cost}{\mathcal{C}}
\newcommand{\sav}{\mathcal{S}}
\newcommand{\kl}{\mathrm{kl}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Area}{\mathrm{Area}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{The Price of Small Bias:\\ Minimax Query Complexity for Weighted Mean Estimation}
\author{Vincent Mirabelli\thanks{Undergraduate economics student. Correspondence: \href{mailto:projectkokoro.research@gmail.com}{\mbox{projectkokoro.research@gmail.com}}. ORCID \href{https://orcid.org/0009-0008-4124-7620}{0009-0008-4124-7620}. The author directed and coordinated the research. AI systems produced the mathematics, the formal proofs and the text outside the Author's Note; see Section~\ref{sec:disclosure}.}}
\date{Preprint, January 2027}

\hypersetup{pdftitle={The Price of Small Bias: Minimax Query Complexity for Weighted Mean Estimation},pdfauthor={Vincent Mirabelli}}
\begin{document}
\maketitle

\begin{abstract}
A population holds $N$ records. Each has a value in $[0,1]$ and a weight in $[\rho,1]$, and both are hidden until the record is read. An adaptive randomized audit reads records and reports one score, always inside one fixed interval of length one. Its mean must be within $\eps$ of $(1-z)^m$ for every population, where $z$ is the weighted mean of the values. We ask how many distinct records it must read on average in the worst case, and in particular how much the allowed bias $\eps$ saves.

Write the cost as $(m-c\sqrt\eps)/\rho$. We study $c$ as $\rho,\eps\to0$ with $N\rho\sqrt\eps\to\infty$. The population in which every value is $0$ and every weight is $\rho$ looks hardest, and for $m=2$ it alone would allow $c=2\sqrt2$. We show that this is not the answer. For every real $m\ge1$,
\[
\limsup c\ \le\ 2\sqrt m\,\bigl(1-\tfrac14e^{-\Lambda m}\bigr)<2\sqrt m ,\qquad e^{\Lambda}=1+2\Lambda,\ \Lambda\approx1.256 .
\]
For the weighted mean itself ($m=1$) we construct audits and prove bounds that together give $1.346\le\liminf c\le\limsup c\le1.555$. For the square ($m=2$) the corresponding interval is $[2.331,2.664]$. The audits work for averages over subsets of any size. Whether $c$ has a limit, and its value, remain open.

The main theorems are verified in Lean~4. No human specialist has reviewed this work, and its originality has not been independently established.
\end{abstract}

\section*{Author's Note}
This research emerged out of a project I was actually interested in, designing and creating an anime ratings predictor and tool for favorite discovery. Given our limited and incomplete access to broader preference data, we could not fully understand the workings of viewers' preferences.

The reason I pursued this research and eventually released it publicly is because I thought it would be cool to see what AI available on a \$20 sub can really do, as a way to puff up my pride a little, and to bolster my weak résumé.

Unlike the larger project, which I take a personal interest in and can offer some limited direction and advice, I had and continue to have no knowledge of this domain. I do not understand the fine details of the proof at all, nor do I claim to. This work, besides this author's note, was carried out entirely by AI agents I directed.

I am reasonably confident that it is accurate because it is Lean verified (on two devices), and I threw a bunch of cross-model agents at it for criticism, but I wouldn't stake my life on it.

Ideally, someone knowledgeable on the subject at hand could run through the paper's claims to determine if it presents anything novel, actionable, or contributive to the field (in any meaningful way), as well as if its claims actually check out.

I'd like to develop some understanding of this stuff, but I just don't have the knowledge at hand currently, and I felt the need to plant my figurative flag now rather than risk someone else publishing a similar claim first. Despite the rush, I feel I did as much as I could to ensure the quality of the work, given my abilities and knowledge.

If, for some reason, you'd like to reach out to me, email projectkokoro.research@gmail.com.

\tableofcontents

\section{Introduction}

\subsection{The question}

Suppose we want the weighted mean of some quantity over a large population, but the weights are as hidden as the values. Each record must be opened to learn either one. We know only that every weight lies between $\rho$ and $1$. How many records must be opened?

If the estimate must be exactly unbiased, and must lie in an interval of length one, the answer for large populations is about $1/\rho$ in the worst case. In practice a small bias is often acceptable. This paper asks what a bias of size $\eps$ buys. The saving turns out to be of order $\sqrt\eps/\rho$. We study the constant in front.

The constant is interesting because the obvious way to find it gives the wrong answer. One population looks hardest. It contains only records of value $0$ and minimal weight, so an audit sees nothing useful and can only wait until it is safe to stop. Its cost can be computed exactly (Section~\ref{sec:alllow}). An audit tuned to that population alone must, however, pay for it elsewhere: any audit that is valid on all populations saves strictly less. We prove this for the targets $(1-z)^m$ with real $m\ge1$, with an explicit gap.

\subsection{A worked example}\label{sec:example}

A moderator wants the share of views that go to harmful posts. Record $i$ is a post. Its value $v_i$ is $1$ if the post is harmful and $0$ if not, and its weight $w_i$ is its view count divided by a known maximum. Posts with fewer than $1\%$ of the maximum are excluded, so $\rho=0.01$. Opening a post costs reviewer time and reveals both numbers. The target is $z=\sum w_iv_i/\sum w_i$, or equivalently $1-z$.

\emph{Why a simple average fails.} Drawing posts uniformly and averaging values ignores views. Dividing an average of $w_iv_i$ by an average of $w_i$ is biased, and the size of the bias depends on the unknown weights. Scaling one draw up to correct for the weights would need their mean, which is unknown, and the score would no longer be confined to a unit interval.

\emph{An exact audit.} Draw a post uniformly, and accept it with probability equal to its weight. Repeat until a post is accepted, and report one minus its value. An accepted post has probability proportional to its weight, so the report has mean exactly $1-z$ and lies in $[0,1]$. It takes $1/\bar w$ draws on average, where $\bar w$ is the mean weight. This is at most $1/\rho=100$, and equals $100$ when every weight is minimal. (Draws may repeat a post. In a large population repeats are rare, so draws and distinct posts nearly agree.)

\emph{Allowing bias.} Now let the mean of the report be off by at most $\eps$ for every population. We could stop early: after a long run without an acceptance, guess. If all weights are minimal this saves time. But the guess is wrong for some populations in which a few heavy posts carry much of the weight, and the audit cannot tell these apart quickly. Adaptive rules can repair part of the damage by looking a little longer when they see something heavy. The question is how much can be saved after the best possible repair, when the audit may choose its next step from everything it has seen.

With $\eps=0.01$ the leading-order saving $c\sqrt\eps/\rho$ is $10c$ reads. Our bounds say that in the limit $c$ lies between $1.346$ and $1.555$ for $m=1$, so the saving is about $13$ to $16$ reads out of $100$. The population with all weights minimal would by itself suggest $c=2$, or $20$ reads. These figures ignore lower-order terms. Our theorems are asymptotic and give no guarantee at these particular values.

\subsection{Results}\label{sec:results}

Precise definitions are in Section~\ref{sec:model}. A \emph{frame} is a list of $N$ records $(v_i,w_i)\in[0,1]\times[\rho,1]$. For a subset $H$ of the records let $z_H$ be the weighted mean over $H$. The target is
\begin{equation}\label{eq:target}
F_{m,n}=\text{average of }(1-z_H)^m\text{ over all }H\text{ with }|H|=n .
\end{equation}
For $n=N$ this is $(1-z)^m$. We use powers of $1-z$ because $1-z$ is largest at the frame with all values $0$. By symmetry the case $m=1$ covers $z$ itself.

Let $\cost_{m,n,N}(\rho,\eps)$ be the least worst-case expected number of distinct reads among audits with bias at most $\eps$ on every frame, and put
\[
\sav_{m,n,N}(\rho,\eps)=\frac{m-\rho\,\cost_{m,n,N}(\rho,\eps)}{\sqrt\eps}.
\]
Thus $\cost=(m-\sav\sqrt\eps)/\rho$. Larger $\sav$ means a cheaper audit. Lower bounds on cost are \emph{upper} bounds on $\sav$. The number $m/\rho$ is a normalization. For $m=1$ and $m=2$ it is the limiting cost of exactly unbiased audits. We do not claim that for other real $m$.

Let $\Lambda>0$ be the positive root of $e^\Lambda=1+2\Lambda$. It lies in $[1.25,1.26]$ and is $1.2564\ldots$

\begin{theorem}[All real powers, full frame]\label{thm:general}
Let $m\ge1$ be real and $c>2\sqrt m\,(1-\frac14e^{-\Lambda m})$. There are $\delta,S>0$ such that for all $N\ge1$, $0<\rho\le\delta$ and $0<\eps\le\delta$ with $N\rho\sqrt\eps\ge S$, every audit with bias at most $\eps$ for the target $(1-z)^m$ has worst-case expected cost at least $(m-c\sqrt\eps)/\rho$. This holds even if the audit is only required to be valid on frames made of the two records $(0,\rho)$ and $(1,1)$.

Consequently, if $\rho\to0$, $\eps\to0$ and $N\rho\sqrt\eps\to\infty$ in any manner,
\[
\limsup\ \sav_{m,N,N}(\rho,\eps)\ \le\ 2\sqrt m\,\bigl(1-\tfrac14e^{-\Lambda m}\bigr)\ <\ 2\sqrt m .
\]
\end{theorem}

\begin{theorem}[The weighted mean, $m=1$]\label{thm:mean}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item For every $c<\sqrt{2e/3}$ there are $R,E>0$ such that for all $0<\rho\le R$, $0<\eps\le E$ and all $1\le n\le N$ there is an audit with bias at most $\eps$ and worst-case expected cost at most $(1-c\sqrt\eps)/\rho$.
\item Theorem~\ref{thm:general} for $m=1$ holds for every $c>1.555$.
\end{enumerate}
So for $n=N$, in the regime of Theorem~\ref{thm:general}, $\sqrt{2e/3}\le\liminf\sav\le\limsup\sav\le1.555$, where $\sqrt{2e/3}=1.3461\ldots$
\end{theorem}

\begin{theorem}[The square, $m=2$]\label{thm:square}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item For every $c<\sqrt{2e}$ there are $R,E>0$ such that for all $0<\rho\le R$, $0<\eps\le E$ and all $1\le n\le N$ there is an audit with bias at most $\eps$ and worst-case expected cost at most $(2-c\sqrt\eps)/\rho$.
\item For $n=N$, Theorem~\ref{thm:general} for $m=2$ holds for every $c>\dfrac{10\sqrt{70}}{35-2\log6}=2.6631\ldots$
\item For every $1\le n\le N$: if $\rho\le10^{-6}$, $\sqrt\eps\le5\cdot10^{-7}$ and $n\rho\sqrt\eps\ge10^4$, every audit with bias at most $\eps$ has worst-case expected cost greater than $\bigl(2-\frac{10\sqrt6}9\sqrt\eps\bigr)/\rho$, where $\frac{10\sqrt6}9=2.7216\ldots$
\end{enumerate}
Here $\sqrt{2e}=2.3316\ldots$ As in Theorem~\ref{thm:general}, the bounds in (b) and (c) hold even for audits valid only on frames made of $(0,\rho)$ and $(1,1)$.
\end{theorem}

\begin{theorem}[The frame that looks hardest]\label{thm:alllow}
Let $m=2$ and $\eta>0$. There are $\delta,S>0$ such that for all $1\le n\le N$, $0<\rho\le\delta$, $0<\eps\le\delta$ with $n\rho\sqrt\eps\ge S$, the least expected cost \emph{at the frame with all records $(0,\rho)$}, among audits with bias at most $\eps$ on every frame, lies between $\bigl(2-(2\sqrt2+\eta)\sqrt\eps\bigr)/\rho$ and $\bigl(2-(2\sqrt2-\eta)\sqrt\eps\bigr)/\rho$.
\end{theorem}

Since $\frac{10\sqrt6}9<2\sqrt2=2.8284\ldots$, Theorems~\ref{thm:square}(c) and~\ref{thm:alllow} show that this frame does not determine the worst case, even at leading order in the saving. Table~\ref{tab:summary} summarizes the constants.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Target & Subset size & $\liminf\sav\ge$ & $\limsup\sav\le$\\
\midrule
$m=1$ & $n=N$ & $\sqrt{2e/3}\approx1.346$ & $1.555$\\
$m=1$ & $n<N$ & $\sqrt{2e/3}\approx1.346$ & none stated\\
$m=2$ & $n=N$ & $\sqrt{2e}\approx2.332$ & $10\sqrt{70}/(35-2\log6)\approx2.663$\\
$m=2$ & $n<N$ & $\sqrt{2e}\approx2.332$ & $10\sqrt6/9\approx2.722$\\
real $m\ge1$ & $n=N$ & none stated & $2\sqrt m\,(1-\frac14e^{-\Lambda m})$\\
\bottomrule
\end{tabular}
\caption{Proved bounds on the normalized saving. The upper bounds on $\limsup\sav$ assume $n\rho\sqrt\eps\to\infty$ as well as $\rho,\eps\to0$. The lower bounds on $\liminf\sav$ need only $\rho,\eps\to0$.}\label{tab:summary}
\end{table}

None of these statements says that $\sav$ converges. The audits in (a) are uniform: $R$ and $E$ depend on $c$ only, and no relation between $\rho$ and $\eps$ is assumed.

\subsection{Ideas}\label{sec:ideas}

\emph{Lower bound on cost.} Plant heavy records independently at random. To the audit, distinct reads then look like flips of a coin with a small unknown success rate. Validity ties the mean score at each rate to the target. If the audit stops early without a hit, its score at small rates is too low, and it must make up the difference by awarding points after hits. We compare two rates whose ratio is a constant $k$. Points after one hit are more useful at the lower rate than we want them to be, so the repair has to come after two or more hits. But an audit can only award points at the higher rate and withhold them at the lower rate if it can tell the two apart after the second hit, and that takes time. A change-of-measure inequality along the query tree makes this exact (Section~\ref{sec:lower}).

\emph{Audits.} The gap audit stops early, and after two hits close together it waits for a third and gives an award with a probability that depends on the length of the wait. This probability is chosen so that the awards repay the early stop exactly, up to a cutoff of order $1/(\rho\sqrt\eps)$. What is left is at most the allowed bias (Section~\ref{sec:audits}).

\emph{Why $e^\Lambda=1+2\Lambda$.} The general bound holds for a two-parameter family of tests. The number $\Lambda$ arises from one convenient choice. We do not claim that the exponent is optimal.

\section{Model}\label{sec:model}

Fix $0<\rho\le1$ and $N\ge1$. A \textbf{record} is a pair $(v,w)$ of a value and a weight. A \textbf{frame} is a list of $N$ records, and it is \textbf{admissible} if $v_i\in[0,1]$ and $w_i\in[\rho,1]$ for all $i$. For nonempty $H\subseteq\{1,\dots,N\}$ put $z_H=\sum_{i\in H}w_iv_i/\sum_{i\in H}w_i$.

A \textbf{query tree} is a decision procedure that stops after finitely many reads on every frame. It either stops with a real score, or reads some record $i$ and continues in a way that depends on the pair $(v_i,w_i)$ it sees. An \textbf{audit} is a random query tree, that is, a probability space of seeds and a tree for each seed, chosen before anything is read. The score and the number of reads must be measurable in the seed for every frame.

\begin{definition}\label{def:audit}
An audit for a class of frames must satisfy the \emph{width condition}: there is a number $A$ such that for every frame in the class and every seed, the score lies in $[A,A+1]$. Its \textbf{mean} and \textbf{cost} at a frame are the expected score and the expected number of \emph{distinct} records read. It has \textbf{bias at most $\eps$} for the target \eqref{eq:target} if its mean differs from $F_{m,n}$ by at most $\eps$ on every frame in the class. The \textbf{worst-case cost} is the supremum of the cost over the class.
\end{definition}

Unless stated otherwise the class is that of all admissible frames. $\cost_{m,n,N}(\rho,\eps)$ is the infimum of the worst-case cost over audits with bias at most $\eps$.

\begin{remark}[On the conditions]
(i) The interval is the same for all frames and seeds, but its position $A$ is free. Without a width condition the problem changes: one could read a record rarely and multiply the score. (ii) The bias is bounded after averaging over the seed, separately for each frame. Individual scores may be far from the target. (iii) Every path in a tree ends, but the number of reads need not be bounded over all frames, or over seeds. On binary frames a read has two outcomes, so there each tree is finite. An audit never needs to read a record twice, and repeated reads are not charged.
\end{remark}

\paragraph{Binary frames.} A frame is \emph{binary} if each record is $(0,\rho)$ or $(1,1)$. An audit for all admissible frames is an audit for binary frames. So a lower bound on cost for binary frames holds for the full class. For $n=N$, if a fraction $f$ of the records are $(1,1)$, then
\begin{equation}\label{eq:g}
1-z=g(f):=\frac{\rho(1-f)}{\rho(1-f)+f},\qquad g(f)=\frac1{1+y}\ \text{ if }\ \frac f{1-f}=\rho y .
\end{equation}

\paragraph{Planting.} For $y\ge0$ let $p$ be the probability with odds $p/(1-p)=\rho y$. Make each record $(1,1)$ with probability $p$ and $(0,\rho)$ otherwise, independently. Write $\tau(y)=(1+y)^{-m}$.

\begin{lemma}[Planted target]\label{lem:planted}
Let $m\ge1$. There is $K=K(m)$ such that for $0<\rho\le1$, $1\le n\le N$ and $0\le y\le1$ the planted mean of $F_{m,n}$ lies between $\tau(y)$ and $\tau(y)+Ky/(n\rho)$. The lower bound holds for all $y\ge0$.
\end{lemma}

\begin{proof}
For a fixed $H$ of size $n$, the fraction $f$ of planted records in $H$ has the law of a binomial$(n,p)$ variable divided by $n$. So it is enough to treat $\E\,g(f)^m$. The function $g$ is convex, decreasing and nonnegative, so $g^m$ is convex, and Jensen's inequality gives the lower bound.

For the upper bound let $w_0=g(p)=1/(1+y)\in[\frac12,1]$. There is $K_0=K_0(m)$ with $v^m\le w_0^m+mw_0^{m-1}(v-w_0)+K_0(v-w_0)^2$ for all $v\in[0,1]$ and $w_0\in[\frac12,1]$: near $w_0$ this is Taylor's formula, and elsewhere the left side minus the linear part is bounded. Let $D(f)=\rho+(1-\rho)f$. Then
\[
g(f)-g(p)=-\frac{\rho(f-p)}{D(f)D(p)} .
\]
As $D(f)\ge\rho$ and $D(p)\ge\rho$, $(g(f)-w_0)^2\le(f-p)^2/\rho^2$. Writing $\frac1{D(f)}=\frac1{D(p)}-\frac{(1-\rho)(f-p)}{D(f)D(p)}$ and using $\E(f-p)=0$,
\[
\E(g(f)-w_0)=\frac{\rho(1-\rho)}{D(p)^2}\,\E\frac{(f-p)^2}{D(f)}\le\frac{\E(f-p)^2}{\rho^2}.
\]
Finally $\E(f-p)^2\le p/n\le\rho y/n$. So the claim holds with $K=m+K_0$.
\end{proof}

\section{The frame that looks hardest}\label{sec:alllow}

Let $o$ be the \textbf{all-low frame}, in which every record is $(0,\rho)$. There $z=0$, so the target has its largest value $1$.

\begin{proof}[Proof of Theorem~\ref{thm:alllow}]
Put $\theta=\sqrt{2\eps}$. All constants in $O(\cdot)$ are absolute. We must show that the least cost at $o$ is $(2-2\theta+o(\sqrt\eps))/\rho$.

\emph{Lower bound.} Let an audit have bias at most $\eps$. Let $D$ be the number of distinct records it reads at $o$. Plant at $y>0$, independently of the seed. With probability $(1-p)^{D}$, given the seed, none of the records read at $o$ is altered, and then the audit behaves as it does at $o$. Otherwise the two scores differ by at most $1$. So the mean at $o$ exceeds the planted mean by at most $1-\E(1-p)^D$. By validity and Lemma~\ref{lem:planted}, for $y\le 1$,
\[
\E(1-p)^D\ \le\ (1+y)^{-2}+2\eps+\frac{Ky}{n\rho} .
\]
By Jensen's inequality and $1-p=(1+\rho y)^{-1}\ge e^{-\rho y}$ the left side is at least $e^{-\rho y\,\E D}$. Take $y=\theta$. Since $\log(1+\theta)\ge\theta-\theta^2/2$ and $\log(1+u)\le u$,
\[
\rho\,\E D\ \ge\ \frac{2\log(1+\theta)-(1+\theta)^2\bigl(\theta^2+\frac{K\theta}{n\rho}\bigr)}\theta\ \ge\ 2-2\theta-O(\theta^2)-O\Bigl(\frac1{n\rho}\Bigr),
\]
and $1/(n\rho)=o(\sqrt\eps)$ because $n\rho\sqrt\eps\to\infty$.

\emph{Upper bound.} Let $d>0$ with $d+1\le N$ and consider this audit. (Below $d\le2/\rho$, and $N\ge n\ge S/(\rho\sqrt\eps)$ is larger.) Read a uniformly random set of $\lfloor d\rfloor$ or $\lfloor d\rfloor+1$ records, with mean size $d$. If all are $(0,\rho)$, report $1-\eps$. Otherwise read the whole frame, and report a number in $[-\eps,1-\eps]$ that depends only on the frame and is chosen below. The cost at $o$ is $d$. At a frame with $t\ge1$ records different from $(0,\rho)$, let $\psi_t$ be the probability that the sample misses all of them. By choosing the second number we can give the audit any mean between $1-\eps-(1-\psi_t)=\psi_t-\eps$ and $1-\eps$. The target $F$ is at most $1$, so a mean in $[F-\eps,F+\eps]$ is available if $\psi_t\le F+2\eps$.

Since altered records have $w\le1$ and $v\le1$, $F$ is at least the average of $g(|H\cap T|/n)^2$, where $T$ is the set of altered records. By convexity $F\ge g(t/N)^2=(1+y)^{-2}$, where $y\in(0,\infty]$ is given by $t/(N-t)=\rho y$. A sample without replacement misses $T$ with probability at most $(1+\rho y)^{-k}$ if it has size $k$. So for $d=k+\vartheta$ with $0\le\vartheta<1$, and $p=\rho y/(1+\rho y)$,
\begin{equation}\label{eq:miss}
\psi_t\le(1-p)^k(1-\vartheta p)\le e^{-pd} .
\end{equation}
It remains to choose $\rho d=2-2\theta+O(\theta^2+\rho\theta)$ so that $\psi_t\le(1+y)^{-2}+\theta^2$ for all $y$.

\emph{Case $y\le1$.} By \eqref{eq:miss} it suffices that $\rho d\ge(1+\rho y)\Phi$, where $\Phi=-\frac1y\log((1+y)^{-2}+\theta^2)$. From $\log(1+y)\le y-\frac{y^2}2+\frac{y^3}3$ and $\log(1+u)\ge u-\frac{u^2}2$,
\[
\Phi\le2-y+\tfrac23y^2-\frac{\theta^2}y+\frac{8\theta^4}y,\qquad \Phi\le2 .
\]
If $12\theta\le y\le1$, and $\rho\le\frac1{24}$, $\theta^2\le\frac18$, then $(1+\rho y)\Phi$ is at most $2-\frac y3+\frac y{12}\le2-3\theta$. If $y\le12\theta$, then $-y-(1-8\theta^2)\frac{\theta^2}y\le-2\theta+O(\theta^3)$ by the inequality between arithmetic and geometric means, and the other terms are $O(\theta^2+\rho\theta)$.

\emph{Case $y>1$.} Since $k\ge d-1$, it suffices that $\rho d\ge2\rho\frac{\log(1+y)}{\log(1+\rho y)}+\rho$. The function $(1+u)\log(1+u)$ is convex and vanishes at $0$, which implies that the ratio decreases in $y$. So the right side is at most $2\rho\log2/\log(1+\rho)+\rho\to2\log2<2$. For $y=\infty$, $\psi_t=0$ once $k\ge1$.

The terms $O(\theta^2+\rho\theta)$ are $o(\sqrt\eps)$, which proves the upper bound.
\end{proof}

\begin{remark}\label{rem:benchmark}
With $m$ in place of $2$ the same calculation suggests that the all-low frame alone gives the constant $2\sqrt m$. This is why we compare with $2\sqrt m$. Only the case $m=2$ has been formalized, and no theorem below depends on the remark.
\end{remark}

\section{Lower bounds on cost}\label{sec:lower}

Throughout, $k>1$ and $L>0$ are parameters, and
\[
E=e^L-1,\qquad \kappa=\log k-1+\frac1k\ \ (\ge0).
\]

\begin{proposition}\label{prop:family}
Suppose $k(L+\kappa)\le E$. Let $m\ge1$ be real, and let $c>0$ satisfy
\begin{equation}\label{eq:family}
c^2(E-L)^2>4mE\bigl(E-k(L-\kappa m)\bigr) .
\end{equation}
Then the conclusion of Theorem~\ref{thm:general} holds for $c$ with $n=N$: for small $\rho,\eps$ and large $N\rho\sqrt\eps$, every audit valid on binary frames has worst-case cost at least $(m-c\sqrt\eps)/\rho$.
\end{proposition}

We first prove an inequality for a single deterministic tree that flips a coin, then average it over seeds.

\subsection{An inequality for one tree}

Consider a deterministic finite tree that flips a coin of unknown success rate, calls a success a \emph{hit}, and stops with a score in $[0,1]$. Let $P(x)$ and $T(x)$ be its mean score and mean number of flips at rate $x$. Let $d$ be the number of flips it makes if no hit occurs, and $a$ its score in that case. For $\zeta>0$ take the two rates
\[
p=\frac{k\zeta}{1+k\zeta},\qquad q=\frac\zeta{1+\zeta},\qquad\text{so that } q\le p\le kq .
\]
The relative entropy of one flip satisfies
\begin{equation}\label{eq:kl}
\kl(p,q)=p\log k+\log\frac{1+\zeta}{1+k\zeta}\le p\log k-\frac{(k-1)\zeta}{1+k\zeta}=\kappa p .
\end{equation}

\begin{lemma}\label{lem:tree}
Let $E\ge L$. Then
\begin{multline}\label{eq:tree}
L\bigl(P(p)+1-a\bigr)-kE\bigl(P(q)+1-a\bigr)+kE(1-q)^d\\-(L+\kappa)(1-p)^d+\kappa\ \le\ \kappa\,p\,T(p).
\end{multline}
\end{lemma}

\begin{proof}
\emph{Step 1: after two hits.} For every tree and every $r>0$,
\begin{equation}\label{eq:s1}
L\,P(p)-\frac Ek\,r\,P(q)\ \le\ \kappa\,p\,T(p)+\frac rk-\log r+\log k-1 .
\end{equation}
We use induction on the tree, and throughout that scores are nonnegative. At a leaf the inequality is linear in the score, so it is enough to check scores $0$ and $1$. Put $u=r/k$. At $0$ it says $\log u\le u-1$. At $1$ it says $\log(e^Lu)\le e^Lu-1$. At a flip, apply the induction hypothesis to the two subtrees with $r$ replaced by $r\frac{1-q}{1-p}$ after a miss and $r\frac qp$ after a hit, and average with weights $1-p$ and $p$. The terms in $r/k$ average to $r/k$. The logarithms add exactly $\kl(p,q)\le\kappa p$, which is the charge for the flip.

\emph{Step 2: after one hit.} For every tree, $L\,P(p)-E\,P(q)\le\kappa\,p\,T(p)$. At a leaf this holds since $E\ge L$. At a flip, after a miss use the induction hypothesis and $1-q\ge1-p$. After a hit use \eqref{eq:s1} with $r=1$, whose last terms sum to $\kappa$, and $q\ge p/k$.

\emph{Step 3: from the start.} Let $\tilde P(x)=P(x)-(1-x)^da$ be the part of the mean score earned after at least one hit. Then
\[
L\tilde P(p)-kE\tilde P(q)\le\kappa\bigl(p\,T(p)-1+(1-p)^d\bigr).
\]
If the tree is a leaf, both sides vanish. Otherwise use induction and $1-q\ge1-p$ after a miss, and Step 2 with $kq\ge p$ after a hit.

\emph{Step 4: the score without a hit.} Subtracting, \eqref{eq:tree} follows from Step 3 if
\[
(1-a)\Bigl[L\bigl(1-(1-p)^d\bigr)-kE\bigl(1-(1-q)^d\bigr)\Bigr]\le0 .
\]
This holds because $L\le E$ and $1-(1-p)^d\le k(1-(1-q)^d)$, by induction on $d$ from $p\le kq$ and $q\le p$.
\end{proof}

Step 4 shows that an audit cannot gain by reporting less than the maximum when it sees no hit.

\begin{lemma}\label{lem:linear}
Suppose $k(L+\kappa)\le E$, and let $B(s)=kE\,e^{-s}-(L+\kappa)e^{-ks}$. For every $s_0\ge0$,
\[
kE(1-q)^d-(L+\kappa)(1-p)^d\ \ge\ B(s_0)+B'(s_0)(\zeta d-s_0)-(L+\kappa)k^2\zeta^2d ,
\]
and $B'(s_0)\le0$.
\end{lemma}

\begin{proof}
We have $(1-q)^d=(1+\zeta)^{-d}\ge e^{-\zeta d}$. Also $\frac1{1+u}\le1-u+u^2\le e^{-u}+u^2$ for $u\ge0$, so $(1-p)^d\le e^{-k\zeta d}+k^2\zeta^2d$. The left side is therefore at least $B(\zeta d)-(L+\kappa)k^2\zeta^2d$. For $s\ge0$ the assumption gives $B''(s)\ge e^{-s}k\bigl(E-k(L+\kappa)\bigr)\ge0$ and $B'(s)\le-e^{-s}k(E-L-\kappa)\le0$. So $B$ lies above its tangent at $s_0$.
\end{proof}

\subsection{From trees to audits}

\begin{proof}[Proof of Proposition~\ref{prop:family}]
Take an audit that is valid on binary frames, with scores in $[A,A+1]$ and worst-case cost at most $b$. Let $0<t\le1/k$ and $\zeta=\rho t$. Plant at odds $k\rho t$ (rate $p$) or $\rho t$ (rate $q$). Given the seed, reads of distinct records are independent flips. Repeated reads give no information, and we remove them from the trees. So for each seed the audit is a coin-flipping tree, with score equal to the report minus $A$. Combine Lemmas~\ref{lem:tree} and~\ref{lem:linear}. The result is linear in $P(p)$, $P(q)$, $a$, $T(p)$ and $d$, so it can be averaged over the seed. From now on these letters denote the averages. Here $T(p)\le b$, because it is an average of costs over binary frames, and $d\le b$, because it is the cost at the all-low frame.

Validity and Lemma~\ref{lem:planted} give
\[
P(p)\ge\tau(kt)-\eps-A,\qquad P(q)\le\tau(t)+\frac{Kt}{N\rho}+\eps-A,\qquad 1-a\le\eps+A .
\]
The left side of \eqref{eq:tree} contains $L\,P(p)-kE\,P(q)-(kE-L)(1-a)$, and $kE\ge L$. Substituting, $A$ cancels, and with $p\le k\zeta$ we get
\begin{multline}\label{eq:key}
L\,\tau(kt)-kE\,\tau(t)-2kE\eps-\frac{kEK\,t}{N\rho}+B(s_0)-s_0B'(s_0)+\kappa\\
\le\ \bigl[\kappa k\,\rho t+(L+\kappa)k^2\rho^2t^2-B'(s_0)\rho t\bigr]\,b .
\end{multline}

Suppose now that $b<(m-c\sqrt\eps)/\rho$. Choose $\beta>0$, to be fixed below, and let $t$ be defined by $\beta t=c\sqrt\eps$. For small $\eps$ we have $kt\le1$ and $s_0:=(m-\beta t)t\ge0$, and $\rho tb\le s_0$. Then the terms with $B'(s_0)$ cancel in \eqref{eq:key}. Expand in $t$, using $\tau(y)=1-my+\frac{m(m+1)}2y^2+O(y^3)$ and the Taylor series of $B$ at $0$. The constant terms cancel: $L-kE+kE-(L+\kappa)+\kappa=0$. The linear terms cancel as well: $-Lmk+kEm+m\bigl(k(L+\kappa)-kE\bigr)-\kappa km=0$. The quadratic term of the left side minus the right side is $kt^2$ times
\begin{equation}\label{eq:quad}
(E-L)\beta-\frac m2\bigl(E-k(L-\kappa m)\bigr)-\frac{2E\beta^2}{c^2},
\end{equation}
where we used $\eps=\beta^2t^2/c^2$. With $\beta=\frac{(E-L)c^2}{4E}$ this equals
\[
\frac1{8E}\Bigl[c^2(E-L)^2-4mE\bigl(E-k(L-\kappa m)\bigr)\Bigr]>0 .
\]
The remaining terms are $O(t^3)+O(\rho t^2)+O(t/(N\rho))$, with constants depending on $m,k,L,c$ only. Each is smaller than any fixed multiple of $t^2$ once $\rho$ and $\eps$ are small and $N\rho\sqrt\eps$ is large. This contradicts \eqref{eq:key}.
\end{proof}

\subsection{Choosing the parameters}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Let $k=e^\Lambda=1+2\Lambda$ and $L=\Lambda m+\frac54$. Then $k\kappa=k\Lambda-k+1=\Lambda(2\Lambda-1)$, and
\[
k(L-\kappa m)=(1+2\Lambda)\bigl(\Lambda m+\tfrac54\bigr)-\Lambda(2\Lambda-1)m=2L+D,\qquad D=\tfrac54(2\Lambda-1)\ge1.875 ,
\]
since $\Lambda\ge1.25$. The condition $k(L+\kappa)\le E$ reads $(1+2\Lambda)(\Lambda m+\frac54)+\Lambda(2\Lambda-1)\le e^{5/4}e^{\Lambda m}-1$. At $m=1$ the left side is less than $10.8$ and the right side is more than $11.2$. The derivative of the left side in $m$ is $\Lambda(1+2\Lambda)$ and that of the right side is larger for $m\ge1$.

Let $\gamma=\frac14e^{-\Lambda m}$. Then $2\gamma E\le\frac12e^{5/4}<1.75<D$. Since $E(E-2L)\le(E-L)^2\le E^2$,
\[
E\bigl(E-k(L-\kappa m)\bigr)\le(E-L)^2-DE\le(1-2\gamma)(E-L)^2\le(1-\gamma)^2(E-L)^2 .
\]
So \eqref{eq:family} holds whenever $c>2\sqrt m(1-\gamma)$. Apply Proposition~\ref{prop:family}. The statement about the limsup follows from the finite one. (Valid audits exist: read everything and report the target.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(b) and Theorem~\ref{thm:square}(b)]
For $m=2$ take $k=6$ and $L=2\log6$. Then $E=35$, $\kappa=\log6-\frac56$ and $k(L+\kappa)=18\log6-5<35$. Here $k(L-2\kappa)=10$, so \eqref{eq:family} is $c^2(35-2\log6)^2>7000$.

For $m=1$ take $k=6$ and $L=3\log3$. Then $E=26$ and $k(L+\kappa)=18\log3+6\log6-5<26$. Condition \eqref{eq:family} holds for $c\ge1.5544$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}(c)]
For $n<N$ and binary frames, Lemma~\ref{lem:planted} gives the planted mean of the target with error $Kt/(n\rho)$. The steps above use the target in no other way, apart from its value at the all-low frame, which is again $1$. Take $k=10$ and $L=\frac{23}5$. Then $97<E<99$, the condition $k(L+\kappa)\le E$ holds with room to spare, and \eqref{eq:family} for $m=2$ holds for every $c\ge2.69$. In particular it holds for $c=\frac{10\sqrt6}9$, and then $1.76<\beta<1.77$ and the quadratic term, $k$ times \eqref{eq:quad}, is more than $23\,t^2$.

For the explicit thresholds let $\rho\le10^{-6}$, $\sqrt\eps\le5\cdot10^{-7}$ and $n\rho\sqrt\eps\ge10^4$. Then $1.5\sqrt\eps<t<1.6\sqrt\eps\le8\cdot10^{-7}$. For $m=2$ one can take $K_0=1$, so $K=3$, and the term with $K$ is at most $3kEt/(n\rho)<0.2\,t^2$. The term with $\rho^2t^2b$ is at most $2(L+\kappa)k^2\rho t^2<0.002\,t^2$. It remains to bound the Taylor remainders. Since $|\tau'''|\le24$, those of $\tau(kt)$ and $\tau(t)$ contribute at most $4(Lk^3+kE)t^3$. The third derivative of $B(s)-sB'(s)$ is at most $14000$ in absolute value for $0\le s\le2t$, which contributes at most $\frac{14000}6(2t)^3$. Replacing $s_0^2$ by $4t^2$ costs at most $2\beta B''(0)t^3$. Together these are less than $43000\,t^3<0.04\,t^2$. So \eqref{eq:key} fails. The formal proof (\lean{square\_cost\_subset}) uses the same test with slightly rounded coefficients.
\end{proof}

\begin{remark}\label{rem:subsets}
The same substitution appears to extend Theorem~\ref{thm:general} and the sharper constants to $n<N$, with $n\rho\sqrt\eps\to\infty$. We have not formalized that version, so we do not state it as a theorem.
\end{remark}

\section{Audits}\label{sec:audits}

We now prove Theorem~\ref{thm:mean}(a) and Theorem~\ref{thm:square}(a). Let $m\in\{1,2\}$. Assume $\rho<1$.

\subsection{Hits, value coins and exact audits}

It suffices to treat one set $H$ of $n$ records. For $n<N$ the audit first draws $H$ uniformly, and the bounds below are averaged over $H$.

Draw records of $H$ uniformly \emph{with replacement}. The number of distinct reads is at most the number of draws. When a record $(v,w)$ is drawn, toss two coins using the audit's own randomness: call the draw a \textbf{hit} with probability $\frac{w-\rho}{1-\rho}$, and \textbf{good} with probability $1-v$, otherwise \textbf{bad}. Given the frame, the coins are independent across draws. Some audits below stop only with probability one. We discard the null set of seeds on which they do not, so that every path ends. For one draw let $x$ be the probability of a hit, $q_0$ the probability that the draw is good, and $q_1$ the conditional probability that it is good given a hit (any value if $x=0$). Put
\[
s=1-x,\qquad \pi=\pi(x)=\frac\rho{\rho+(1-\rho)x},\qquad\lambda=\frac x\rho .
\]
The mean weight is $\rho+(1-\rho)x$ and the mean of $w(1-v)$ is $\rho q_0+(1-\rho)xq_1$. Hence
\begin{equation}\label{eq:mix}
1-z_H=\pi q_0+(1-\pi)q_1 .
\end{equation}

\begin{lemma}[Exact audit]\label{lem:exact}
For $m\in\{1,2\}$ there is an audit with scores in $\{0,1\}$ and mean exactly $(1-z_H)^m$ that uses at most $m+\mu\pi(x)$ draws on average, where $\mu=m(1-\rho)/\rho$.
\end{lemma}

\begin{proof}
Run $m$ stages. In each stage, before every draw, stop the stage with probability $\rho$ and toss the good/bad coin of one fresh draw. Otherwise draw, and if the draw is a hit, stop the stage with its good/bad coin. A stage stops without a hit with probability $\sum_j\rho((1-\rho)s)^j=\pi$, so by \eqref{eq:mix} it ends good with probability $1-z_H$. Score $1$ if all stages end good. A stage uses on average $\frac{1-\rho}\rho\pi$ draws that look for a hit, and at most one more.
\end{proof}

Since $m+\mu\pi(x)\le m/\rho$, this audit has cost at most $m/\rho$. For a saving we need to stop earlier.

\subsection{Clocks}

Let $T$ be the number of draws, over all $m$ stages, that precede the $m$ stops when there are no hits: $T$ is a sum of $m$ independent variables with $\P(j)=\rho(1-\rho)^j$, $j\ge0$. Then
\[
\E s^T=\pi^m,\qquad\E T=\mu,\qquad\Var T=\frac{m(1-\rho)}{\rho^2}.
\]
Let $h>0$ be small, $\eta=h/\rho$, and $m_0=\mu-\eta$. The \textbf{cap} $M$ is a random integer, independent of everything else, with $\E M=m_0$:
\begin{itemize}[nosep]
\item for $m=2$, $M\in\{\lfloor m_0\rfloor,\lfloor m_0\rfloor+1\}$;
\item for $m=1$, with probability $\frac12$ each, $M$ is one of the two integers next to $m_0-\frac1{\sqrt3\,\rho}$ or next to $m_0+\frac1{\sqrt3\,\rho}$, with these conditional means.
\end{itemize}
So $\rho^2\Var M$ tends to $0$ for $m=2$ and to $\frac13$ for $m=1$, as $\rho,h\to0$. Limits below are in this sense, uniformly and with no relation between $\rho$ and $h$. Define
\[
\alpha:=\lim\frac{\rho^2(\Var T-\Var M)}2=\begin{cases}1&(m=2)\\[1pt]\frac13&(m=1)\end{cases},\qquad
Q=\tfrac12\bigl(\Var T-\Var M+\eta^2-\eta\bigr),\quad r=\Bigl\lceil\frac Q{m_0}\Bigr\rceil .
\]
Then $\rho^2Q\to\alpha$ and $\rho r\to\alpha/m$, that is $\frac12$ for $m=2$ and $\frac13$ for $m=1$. For $j\ge0$ and $\ell\ge2$ put
\[
\Delta(j)=\E(j-T)_+-\E(j-M)_+,\qquad S(\ell)=\sum_{j=1}^{\ell-1}\Delta(j),
\]
\[
\Area(\ell)=\E\,\#\{(i,b):1\le i\le M,\ i<b\le\min(i+r,\ell)\}.
\]

\par\vskip 0pt plus 6\baselineskip\penalty-300\vskip 0pt plus -6\baselineskip
\begin{lemma}\label{lem:S}
\leavevmode
\begin{enumerate}[label=(\roman*),nosep]
\item $\displaystyle\pi^m-\E s^M=x^2\sum_{\ell\ge2}\Delta(\ell-1)s^{\ell-2}$ for $0<x\le1$.
\item If $j\ge\max M$, then $S(j+1)=Q-\eta(j-m_0)-R_j$ with $R_j=\frac12\E(T-j)_+(T-j-1)\ge0$.
\item For small $\rho,h$ there is a last index $L$ with $S(L)\ge0$. We have $S\ge0$ on $[2,L]$, $-\eta\le\Delta(\ell-1)<0$ for $\ell>L$, and $L-1\ge(1-o(1))\frac\alpha{\rho h}$.
\item For small $\rho,h$, $S(\ell)\le\Area(\ell)$ for $2\le\ell\le L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For an integer $X\ge0$, $s^X=1-xX+x^2\sum_{\ell\ge2}(X-\ell+1)_+s^{\ell-2}$. Apply this to $T$ and $M$, and write $(X-j)_+=X-j+(j-X)_+$. The terms in $\E T-\E M$ cancel because $x^2\sum_{\ell\ge2}s^{\ell-2}=x$.

(ii) For an integer $X$, $\sum_{i=1}^j(i-X)_+=\frac12(j-X)_+(j-X+1)$. For $X=M\le j$ the positive part can be dropped. For $X=T$ dropping it adds $\frac12(T-j)_+(T-j-1)$. Expand the squares.

(iii) For $j\le\min M$, $\Delta(j)=\E(j-T)_+\ge0$. For $j\ge\max M$, $\Delta(j)=\E(T-j)_+-\eta$, which decreases to $-\eta$. For $m=2$ these ranges cover everything. For $m=1$ put $M_\pm=1\pm\frac1{\sqrt3}$. Between the two halves of $M$, $u=\rho j$ lies in $[M_-,M_+]$ up to an error that tends to $0$, and $\rho\Delta(j)$ is uniformly close to $u-1+e^{-u}-\frac12(u-M_-)$, whose minimum, at $u=\log2$, is $\frac12(\log 2+M_--1)>0.05$. So $S$ increases and then decreases without bound, which gives $L$ and the signs. By (ii), $S(j+1)\ge0$ if $\eta(j-m_0)\le Q-R_j$, and $\rho^2R_j\to0$ uniformly as $\rho j\to\infty$. This gives the bound on $L$.

(iv) We have $\rho\min M\to2$ for $m=2$ and $\to M_-=0.4226\ldots$ for $m=1$, so $r<\min M$.

\emph{Small $\ell$.} If $\ell\le r+1$, all pairs $i<b\le\ell$ are counted and $\Area(\ell)=\frac{\ell(\ell-1)}2$, while $S(\ell)=\frac12\E(\ell-1-T)_+(\ell-T)\le\frac{\ell(\ell-1)}2$.

\emph{Large $\ell$.} If $\ell\ge\max M+r$, then $\Area(\ell)=m_0r\ge Q\ge S(\ell)$ by (ii).

\emph{In between}, $u=\rho\ell$ stays in a compact interval, where $\rho^2S(\ell)\to\sigma(u)$ and $\rho^2\Area(\ell)\to A(u)$ uniformly. So it is enough to show $\sigma<A$ on the limiting interval given below: the actual range may exceed it by an amount that tends to $0$, and by continuity the strict inequality persists.

For $m=2$ the interval is $[\frac12,\frac52]$ and $\sigma(u)=1-(u+3)e^{-u}+\frac12(2-u)_+^2$. On $[\frac12,2]$, $\sigma$ is convex, since $\sigma''=1-(u+1)e^{-u}$, with $\sigma(\frac12)<0.003$ and $\sigma(2)<0.33$, while $A(u)=\frac u2-\frac18$ is linear, with end values $\frac18$ and $\frac78$. On $[2,\frac52]$, $\sigma\le1-\frac{11}2e^{-5/2}<0.55$ and $A\ge\frac78$.

For $m=1$ the interval is $[\frac13,M_++\frac13]$ and $\sigma'(u)=u-1+e^{-u}-\frac12(u-M_-)_+-\frac12(u-M_+)_+$.
On $[\frac13,M_-]$, $\sigma(u)=\frac{u^2}2-u+1-e^{-u}\le\frac{u^3}6$, which is convex and lies below the linear function $A(u)=\frac u3-\frac1{18}$ at both ends.
On $[M_-,M_+]$, the two halves of $M$ contribute to $A$ at least $\frac12(\frac{M_-}3-\frac1{18})>0.042$ and exactly $\frac12(\frac u3-\frac1{18})$. So $A$ is bounded below by a linear function that exceeds $0.084$ at $M_-$ and $0.277$ at $M_+$. Here $\sigma'$ is convex with end values below $0.078$ and $0.207$, and $\sigma(M_-)<0.0127$. Integrating the chord, $\sigma$ is at most a convex function that is below $0.0127$ at $M_-$ and below $0.178$ at $M_+$. So $\sigma<A$.
On $[M_+,M_++\frac13]$, $\sigma(u)=\frac13-e^{-u}<0.19$ and $A\ge0.277$.
\end{proof}

\subsection{The gap rule}

The \textbf{gap rule} makes draws until one of the following happens.
\begin{itemize}[nosep]
\item \emph{No hit in $M$ draws:} score $1$.
\item \emph{A first hit at $i\le M$ and no hit in the next $r$ draws:} score $0$.
\item \emph{A second hit at $b\le i+r$:} continue to the third hit or to draw $L$, whichever is first. Let $\ell$ be the number of draws before the third hit, or $L$ if there is none by then. Score $1$ with probability $S(\ell)/\Area(\ell)$, and $0$ otherwise.
\end{itemize}
If $b\ge L$ no further draws are made; since $L>\max M+r$ for small $\rho$ and $h$, this does not occur. The probabilities are at most one by Lemma~\ref{lem:S}(iv). Let $P(x)$ and $T_\ast(x)$ be the mean score and the mean number of draws.

\begin{lemma}[Bias of the gap rule]\label{lem:gapbias}
For $0\le x\le1$,
\[
0\ \le\ P(x)-\pi^m\ \le\ \eta\,x\,s^{L-1}\ \le\ \frac\eta{e(L-1)}\ \le\ (1+o(1))\frac{h^2}{e\,\alpha} .
\]
\end{lemma}

\begin{proof}
For $x=0$ all terms vanish. Let $x>0$. Two given draws are hits, no other draw up to $\ell$ is, and draw $\ell+1$ is a hit, with probability $x^3s^{\ell-2}$. The expected number of eligible pairs with $b\le\ell$ is $\Area(\ell)$. So the mean award after two hits is
\[
x^2\Bigl[\sum_{\ell=2}^{L-1}x\,s^{\ell-2}S(\ell)+s^{L-2}S(L)\Bigr]=x^2\sum_{\ell=2}^L\Delta(\ell-1)s^{\ell-2},
\]
by summation by parts. Together with Lemma~\ref{lem:S}(i), $P(x)-\pi^m=x^2\sum_{\ell>L}(-\Delta(\ell-1))s^{\ell-2}$, which lies between $0$ and $\eta xs^{L-1}$. Finally $xs^{L-1}\le xe^{-(L-1)x}\le\frac1{e(L-1)}$. Use the bound on $L$.
\end{proof}

\begin{lemma}[Cost of the gap rule]\label{lem:gapcost}
There is an absolute constant $C>0$ such that for small $\rho,h$ and $0\le x\le1$,
\[
\rho\,T_\ast(x)\ \le\ m-m\rho-h+C(h+\rho)\min(\lambda,1).
\]
\end{lemma}

\begin{proof}
For $x=0$ the rule makes $M$ draws and $\rho m_0=m-m\rho-h$. Let $x>0$. The draws up to the first hit or the cap number $(1-\E s^M)/x$ on average. A first hit occurs with probability $1-\E s^M$, and the wait for the second then adds at most $(1-s^r)/x$. A second hit occurs in time with conditional probability $1-s^r$, and the wait for the third adds at most $1/x$. So
\[
\rho\,T_\ast(x)\le\frac{(1-\E s^M)(3-2s^r)}\lambda .
\]

\emph{The limit.} As $\rho,h\to0$ with $\lambda$ fixed, the right side tends to
\[
\Gamma_2(\lambda)=\frac{(1-e^{-2\lambda})(3-2e^{-\lambda/2})}\lambda,\qquad
\Gamma_1(\lambda)=\frac{\bigl(1-e^{-\lambda}\cosh\frac\lambda{\sqrt3}\bigr)(3-2e^{-\lambda/3})}\lambda
\]
for $m=2$ and $m=1$. We claim $\Gamma_m\le m$.

For $m=2$ put $y=e^{-\lambda/2}$. The claim is $f(y)=-4\log y-(1-y^4)(3-2y)\ge0$ on $(0,1]$. We have $f(1)=0$ and $yf'(y)=-4+2y+12y^4-10y^5$. The polynomial $2y+12y^4-10y^5$ has derivative $2(1-y^4)+48y^3(1-y)\ge0$, so it is at most its value $4$ at $y=1$, and $f'\le0$.

For $m=1$, $3-2e^{-\lambda/3}\le1+\frac{2\lambda}3$, so it suffices that $e^{-\lambda}\cosh\frac\lambda{\sqrt3}\ge\frac{1-\lambda/3}{1+2\lambda/3}$. This is clear for $\lambda\ge3$. For $\lambda<3$ the logarithm of the left side minus that of the right vanishes at $0$ and has derivative
\[
\frac1{\sqrt3}\tanh\frac\lambda{\sqrt3}-\frac{\lambda(3-2\lambda)}{9+3\lambda-2\lambda^2} .
\]
For $\lambda\ge\frac32$ this is nonnegative term by term. For $\lambda<\frac32$ use $\tanh u\ge u-\frac{u^3}3$. Nonnegativity then follows from $(9-\lambda^2)(9+3\lambda-2\lambda^2)-27(3-2\lambda)=\lambda(81-27\lambda-3\lambda^2+2\lambda^3)\ge0$.

\emph{The correction.} For $\lambda\ge4$ the bound is at most $3/\lambda\le\frac34$, which is smaller than $m-m\rho-h$. For $\lambda\le4$ let $\gamma=-\log(1-\rho\lambda)/\lambda=\rho(1+O(\rho\lambda))$. By Jensen's inequality on each pair of adjacent integers, $\E s^M\ge e^{-a\lambda}$ for $m=2$ and $\E s^M\ge e^{-a\lambda}\cosh(a'\lambda)$ for $m=1$, where $a=\gamma m_0$ and $a'=\gamma/(\sqrt3\rho)$. Also $s^r=e^{-a''\lambda}$ with $a''=\gamma r$. With these expressions the bound minus $a$ is a smooth function of $(a,a',a'',\lambda)$ that vanishes at $\lambda=0$ and is at most $0$ at the limiting parameters. The parameters are within $O(h+\rho)$ of their limits, so the bound is at most $a+O((h+\rho)\lambda)$. Finally $a=\rho m_0+O(\rho\lambda)$.
\end{proof}

\subsection{The audit for the weighted mean}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(a)]
Let $c<\sqrt{2e/3}$. We may assume $c>0$, since for $c\le0$ the exact audit suffices. Choose $\delta\in(0,1)$ with $c^2<(1-\delta)\frac{2e}3$ and let $h^2=(1-\delta)\frac{2e}3\eps$. Let $P$ be the mean score of the gap rule with $m=1$.

\emph{Claim: for small $\rho,\eps$, $0\le P(x)-\pi\le\eps(1+P(x))$ for all $x$.} Put $y=(L-1)x$. By Lemma~\ref{lem:gapbias}, and since $\alpha=\frac13$,
\[
P-\pi\le\eta x s^{L-1}\le(1+o(1))\,3h^2ye^{-y}=(1+o(1))\,2(1-\delta)\eps\cdot ye^{1-y} .
\]
If $y\ge4$, then $ye^{1-y}\le4e^{-3}<\frac12$, and the bound is at most $\eps$. If $y\le4$, the bound is at most $(2-\delta)\eps$ for small $\rho,h$, while $\lambda=\frac y{\rho(L-1)}=O(h)$, so that $P\ge\pi\ge\frac1{1+\lambda}\ge1-\delta$ for small $h$.

\emph{The audit.} Draw one record of $H$ uniformly and toss its value coin. Then make draws and run the gap rule on the hits, as follows.
\begin{itemize}[nosep]
\item \emph{First coin good.} If the first hit is good, stop and put $\sigma=1$. Otherwise follow the gap rule, ignoring all later value coins, and let $\sigma$ be its score. Report $(1-\eps)\sigma$.
\item \emph{First coin bad.} If the first hit is bad, stop and put $\sigma=0$. Otherwise follow the gap rule, and let $\sigma$ be one minus its score. Report $\eps+(1-\eps)\sigma$.
\end{itemize}
All reports lie in $[0,1]$.

\emph{Bias.} Given a good first coin, the conditional target in \eqref{eq:mix} is $\pi+(1-\pi)q_1=q_1+(1-q_1)\pi$. The gap rule scores $1$ when there is no hit, so $\E\sigma=q_1+(1-q_1)P$. With $u=P-\pi$ the conditional error is $(1-q_1)u-\eps\bigl(q_1+(1-q_1)P\bigr)$. It is at least $-\eps$, and by the claim at most $(1-q_1)\eps(1+P)-\eps q_1-\eps(1-q_1)P=(1-2q_1)\eps\le\eps$.
Given a bad first coin, the conditional target is $(1-\pi)q_1$ and $\E\sigma=q_1(1-P)$. The conditional error is $\eps-\eps q_1(1-P)-q_1u$, which is at most $\eps$, and by the claim at least $\eps-\eps q_1(1-P)-\eps q_1(1+P)=(1-2q_1)\eps\ge-\eps$.
So the bias is at most $\eps$.

\emph{Cost.} The audit makes at most $1+T_\ast(x)$ draws on average. Mix it, with weight $\varpi=C'(h+\rho)$, with the exact audit of Lemma~\ref{lem:exact}, which has no bias and makes at most
\[
1+\tfrac{1-\rho}\rho\pi=1+\tfrac1\rho\bigl[1-\rho-(1-\rho)(1-\pi)\bigr]\le1+\tfrac1\rho\bigl[1-\rho-c_1\min(\lambda,1)\bigr]
\]
draws, with an absolute $c_1>0$ for small $\rho$. By Lemma~\ref{lem:gapcost}, if $C'=C/c_1$ the terms in $\min(\lambda,1)$ sum to at most $0$. The cost is then at most $1+\frac1\rho[1-\rho-(1-\varpi)h]=\frac{1-(1-\varpi)h}\rho$, and $(1-\varpi)h\ge c\sqrt\eps$ for small $\rho,\eps$.
\end{proof}

\subsection{The audit for the square}

For $m=2$ the target given $H$ is $(\pi q_0+(1-\pi)q_1)^2$. Value coins now matter in a second way, which needs one more device. Let $A(j)=\E\min(M,j)$ and
\begin{equation}\label{eq:w}
\omega(b)=\frac{(b-1)(1-\rho)^b}{A(b-1)}\qquad(b\ge2).
\end{equation}

\begin{proposition}\label{prop:typed}
For small $\rho,h$ there is an audit with scores in $[0,1]$ whose mean exceeds $(1-z_H)^2$ by exactly $q_0^2(1-q_1)(P(x)-\pi^2)$, where $P$ belongs to the gap rule with $m=2$, and which makes at most $2+\max\{T_\ast(x),m_0\}$ draws on average.
\end{proposition}

\begin{proof}
\emph{The audit.} Draw two records uniformly and toss their value coins.

If at least one is bad, run the exact audit of Lemma~\ref{lem:exact}, using these two coins for the two stages that end without a hit, with a bad coin in the first stage. Stop with score $0$ at the first stage that ends bad.

If both are good, draw and feed the hits to the gap rule. With no hit in $M$ draws, score $1$. If the first hit is bad, continue the gap rule and ignore later value coins. If the first hit is good, at draw $i\le M$, take a second look: draw $U$ uniformly in $[0,1]$, and draw at $b=i+1,i+2,\dots$ as long as $U\le\omega(b)$, but stop at the first hit in this phase. Score $0$ if that hit is bad. Score $1$ if it is good or if there is none.

\emph{$\omega$ is nonincreasing and at most $1$.} We have $\omega(2)=(1-\rho)^2$. Since $A(j+1)=A(j)+\P(M>j)$, the inequality $\omega(j+2)\le\omega(j+1)$ is equivalent to $(1-\rho(j+1))A(j)\le j\,\P(M>j)$. If $j<\lfloor m_0\rfloor$ then $A(j)\le j$ and $\P(M>j)=1$. If $j\ge\lfloor m_0\rfloor$ then $\rho(j+1)\ge\rho m_0\ge1$ and the left side is at most $0$.

\emph{Bias.} In the first case there is none. Let both coins be good. The conditional target is
\begin{equation}\label{eq:sq}
(\pi+(1-\pi)q_1)^2=(1-q_1)\pi^2+q_1-q_1(1-q_1)(1-\pi)^2 .
\end{equation}
Consider the audit. No hit contributes $\E s^M$, and a bad first hit contributes $(1-q_1)(P-\E s^M)$. A good first hit contributes $q_1(1-\E s^M)$ minus the probability that the second look ends with a bad hit. Since $\P(U\le\omega(b'),\,i<b'\le b)=\omega(b)$ and $\sum_{i<b}\P(M\ge i)=A(b-1)$, that probability is
\[
q_1(1-q_1)x^2\sum_{b\ge2}s^{b-2}A(b-1)\omega(b)=q_1(1-q_1)x^2\sum_{b\ge2}(b-1)(1-\rho)^bs^{b-2}=q_1(1-q_1)(1-\pi)^2 .
\]
The sum of the contributions minus \eqref{eq:sq} is $(1-q_1)(P-\pi^2)$.

\emph{Cost.} If a first coin is bad, the second stage starts only after a good hit in the first, so the number of further draws is at most $\frac{1-\rho}\rho\pi(1+(1-\pi))\le\frac{1-\rho}\rho\le m_0$ for small $\rho,h$.
If both are good and $x=0$, there are $m_0$ further draws on average. For $x>0$ the mean number of further draws is linear in $q_1$. At $q_1=0$ it is $T_\ast(x)$. At $q_1=1$ it is $(1-\E s^M)/x$ plus the length of the second look, which is $x\sum_bs^{b-2}A(b-1)\omega(b)=(1-\pi)^2/x$. We claim that this sum is at most $m_0$. For integers $M\ge0$ and $0<x\le1$ one has $\frac{1-s^M}x\le\frac M{1+(M-1)x/2}$ (for $M\ge1$ this says $(1-x)^M\ge\frac{1-(M+1)x/2}{1+(M-1)x/2}$, which is trivial if the numerator is not positive; otherwise take logarithms and differentiate). The right side is concave in $M$, so by Jensen's inequality the claim follows from
\[
\frac{(1-\pi)^2}x\le m_0-\frac{m_0}{1+(m_0-1)x/2}=\frac{m_0(m_0-1)x}{2+(m_0-1)x}.
\]
With $X=(1-\rho)x/\rho$ and $\gamma=(m_0-1)\rho/(1-\rho)$ we have $1-\pi=X/(1+X)$ and $(m_0-1)x=\gamma X$. Since $m_0\ge m_0-1$ it is enough that $2+\gamma X\le\gamma^2(1+X)^2$. This holds for $\gamma\ge\sqrt2$, and here $\gamma\to2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}(a)]
We may assume $0<c<\sqrt{2e}$, since for $c\le0$ the exact audit suffices. Choose $\delta\in(0,1)$ with $c^2<2e(1-\delta)$, and let $h^2=2e(1-\delta)\eps$. By Lemma~\ref{lem:gapbias} with $\alpha=1$, $0\le P-\pi^2\le2\eps$ for small $\rho,\eps$. So the score in Proposition~\ref{prop:typed} exceeds the target on average by an amount in $[0,2\eps]$. Mix this audit, with weight $1-\varpi$, and the exact audit, with weight $\varpi=C'(h+\rho)$. Report the score minus $\eps$. All reports lie in $[-\eps,1-\eps]$ and the bias is at most $\eps$.

By Lemma~\ref{lem:gapcost}, and since $\rho m_0=2-2\rho-h$, the first audit costs at most $2+\frac1\rho[2-2\rho-h+C(h+\rho)\min(\lambda,1)]$. The second costs at most $2+\mu\pi\le2+\frac1\rho[2-2\rho-c_1\min(\lambda,1)]$. With $C'=C/c_1$ the mixture costs at most $\frac1\rho[2-(1-\varpi)h]$, and $(1-\varpi)h\ge c\sqrt\eps$ for small $\rho,\eps$.
\end{proof}

\section{Related work}\label{sec:related}

We describe only what we have checked, and say how. ``Read'' means that we read the relevant theorem statements in the paper. All searches and reading were done by AI systems.

\paragraph{Exact sampling with hidden weights.} Zhang~\cite{zhang} studies exact sampling in proportion to hidden weights that lie in a known interval. The planting lower bound and the cached rejection sampler there are the starting point of our work at $\eps=0$. In our notation they give the least cost $nh_n$ for one exact sample and $n(2h_n-h_n^2)$ for two, where $h_n=1/(1+(n-1)\rho)$. We claim no priority for the zero-bias case. That paper considers exact samplers, with no bias allowance and no real-valued report (main text read).

\paragraph{Bernoulli factories.} With two kinds of record the problem becomes one about coins: from flips of a coin with unknown rate $x$, produce a $[0,1]$-valued score with mean near $\pi(x)^m$. With no error this is a Bernoulli factory~\cite{keane}, and $[0,1]$-valued unbiased estimates and coin outputs are interchangeable~\cite{latuszynski}. Nacu and Peres~\cite{nacu} relate simulation to polynomial approximation and give an approximate algorithm with exponentially small error (read). Mendo~\cite{mendo} finds asymptotically optimal exact factories for a class of power series, using an information bound of Wolfowitz type (read). Huber~\cite{huber} gives factories for linear functions with matching orders (read). The rejection step in Lemma~\ref{lem:exact} is a version of the two-coin algorithm~\cite{goncalves}. None of the papers we read studies how a fixed bias reduces the leading constant of the expected cost. A recent machine-generated preprint of Kato~\cite{kato} studies fixed-sample error and stopping tails for Bernoulli factories near a fair coin. We have read only its abstract and summary page. Koskela et al.~\cite{koskela} construct bounded unbiased estimators (abstract read).

\paragraph{Sequential estimation.} This is the area where earlier results are most likely to be relevant and where our search is weakest. Girshick, Mosteller and Savage~\cite{gms}, Wolfowitz~\cite{wolfowitz}, DeGroot~\cite{degroot} and Simons~\cite{simons} study unbiased sequential estimates and information inequalities. Brown and Gajek~\cite{brown} give information inequalities for Bayes risk. Ghosh, Mukhopadhyay and Sen~\cite{gmsen} is a monograph on the subject. \emph{We could not obtain the full text of these six works and have not read them.} We cite them because they are natural places to look for an earlier form of our bounds. A classical information inequality, used alone, appears to be too weak: by a leading-order calculation that we have not proved in detail, it does not exclude the constant $2\sqrt{m(m+3)/3}>2\sqrt m$.

\paragraph{Lower-bound technique.} Bounds on expected sample size by relative entropy go back to Wald and Hoeffding~\cite{hoeffding} and are standard for bandit problems~\cite{kaufmann} (neither paper read in full). Our inequality in Lemma~\ref{lem:tree} is of this type. Its particular feature is that the entropy is charged only for flips after the second hit, with a linear term for the earlier flips.

\paragraph{Importance sampling and ratio estimation.} The problem is a cousin of survey estimation with unequal probabilities~\cite{horvitz} and of self-normalized importance sampling, where the ratio of two averages is biased. There the usual criterion is mean squared error at a fixed sample size. We ask for bias and bounded range, and count expected reads. Dewasurendra~\cite{dewasurendra} recently determined a minimax mean squared error for importance sampling with an unknown normalizing constant at fixed sample size (two theorem statements read).

\paragraph{Approximate rejection sampling.} Block and Polyanskiy~\cite{block} and Shin, Pang and Jun~\cite{shin} bound the total variation error of approximate rejection sampling from a fixed number of proposals (abstracts read). We bound an expected number of reads, for a scalar functional.

\paragraph{Randomized query complexity.} Our audits are randomized decision trees with real outputs, in the sense going back to Yao~\cite{yao}; see the survey~\cite{buhrman}. That literature mainly concerns Boolean functions and orders of growth. (Both cited for background.)

\medskip
We found no statement equivalent to Theorems~\ref{thm:general}--\ref{thm:alllow}. A search that finds nothing is weak evidence, and this one was limited. The originality of these results has not been independently established.

\section{Limitations and open questions}\label{sec:open}

\begin{itemize}[leftmargin=*]
\item \textbf{Asymptotic results.} Except in Theorem~\ref{thm:square}(c), the thresholds are not explicit. The savings are modest. At $\eps=0.01$ the leading term is about $13$--$16\%$ of the cost for $m=1$ and $12$--$13\%$ for $m=2$.
\item \textbf{Assumptions.} The weight floor $\rho$ is known, records can be drawn uniformly, and scores lie in an interval of length one. If the width condition is dropped or the floor is unknown, the results do not apply.
\item \textbf{Does $\sav$ converge, and to what?} We prove bounds on the lower and upper limits only. For $n=N$ the two bounds differ by about $0.21$ when $m=1$ and $0.33$ when $m=2$.
\item \textbf{Rate of decay.} How does the gap between $2\sqrt m$ and $\limsup\sav$ behave as $m\to\infty$? We prove a relative gap of at least $\frac14e^{-\Lambda m}$.
\item \textbf{Audits for other powers.} We give audits only for $m=1$ and $m=2$.
\item \textbf{Smaller subsets.} For $n<N$ we state a lower bound on cost only for $m=2$; see Remark~\ref{rem:subsets}.
\end{itemize}
Our working notes contain further written arguments on some of these questions, including other smooth targets, and a computer-assisted calculation giving $1.5526$ in place of $1.555$. They are not formally verified, are not part of this paper, and nothing here depends on them.

\section{Formal verification}\label{sec:formal}

\subsection{What is verified}

Theorems~\ref{thm:general}--\ref{thm:alllow} are formalized in Lean~4~\cite{lean4} with Mathlib~\cite{mathlib}. The file \lean{Challenge.lean} defines records, frames, query trees, audits, cost and bias using only Mathlib, and states the theorems in about $160$ lines. The file \lean{Solution.lean} proves the same statements. Table~\ref{tab:lean} gives the correspondence.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Paper & Lean name (\lean{PriceOfSmallBias.}) & Remark\\
\midrule
Definition~\ref{def:audit} & \lean{Audit}, \lean{BiasAtMost}, \lean{Achieves} & \\
Target \eqref{eq:target} & \lean{target} & real exponent\\
Theorem~\ref{thm:general}, finite form & \lean{general\_power} & binary frames\\
Existence and range of $\Lambda$ & \lean{root\_exists} & \\
Theorem~\ref{thm:mean}(a), (b) & \lean{mean\_audit}, \lean{mean\_cost} & \\
Theorem~\ref{thm:square}(a) & \lean{square\_audit} & \\
Theorem~\ref{thm:square}(b) & \lean{square\_cost\_full}, \lean{square\_constant} & \\
Theorem~\ref{thm:square}(c) & \lean{square\_cost\_subset} & explicit thresholds\\
Theorem~\ref{thm:alllow} & \lean{square\_all\_low} & \\
Binary frames suffice for lower bounds & \lean{achieves\_twoKinds} & \\
Proposition~\ref{prop:family} & \lean{SmallBias.Powers.finite\_converse} & library\\
Lemma~\ref{lem:tree} & \lean{SmallBias.Powers.award\_free} & library\\
\bottomrule
\end{tabular}
\caption{Correspondence between the paper and the formal development.}\label{tab:lean}
\end{table}

The Lean statements give bounds for every single audit and use no infimum, so the convention that an infimum of an empty set is $0$ plays no role. The lower bounds are stated for binary frames, which is the stronger form. The limsup and liminf statements in this paper follow at once from the finite ones. The library also proves versions stated with limits along arbitrary filters.

The written proofs and the Lean proofs share their main ideas but are not identical. In Section~\ref{sec:audits} the Lean proof replaces compactness and smoothness arguments by explicit inequalities with fixed numerical margins. Remarks~\ref{rem:benchmark} and~\ref{rem:subsets}, the discussion of $m/\rho$, Section~\ref{sec:related}, and the numerical illustrations are not formalized.

\subsection{What the verification means}

Lean's kernel has checked that the formal statements follow from three standard axioms, \lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}. Mathlib uses them throughout. There is no \lean{sorry} in the proofs and no additional axiom. This does not show that the formal definitions express what we intend, that the prose proofs in this paper are free of error, or that the results are new or interesting. A reader who wants to check the claim should read the definitions in \lean{Challenge.lean} first. The repository documents the exact versions, the commands, and the checks that were run.

\section{How this work was made}\label{sec:disclosure}

\paragraph{The author's role.} The author, an undergraduate economics student, directed and coordinated the research. He set the objectives and constraints, chose which questions to pursue and when to stop, allocated work and computing resources among AI systems from three providers, commissioned the adversarial reviews, and decided on scope and release. The Author's Note describes the limits of his mathematical understanding of the results.

\paragraph{The role of AI systems.} AI systems produced the mathematical derivations, the proofs, the Lean code, the literature search and the text outside the Author's Note. The systems were: Anthropic's Claude (Opus~5.6, with some work by Sonnet~5.6), OpenAI's GPT-6.3~Astra and GPT-6~Luna through Codex, and Google's Gemini (including Gemini Helium and Gemini Deep Research). For part of the square-case work our records name the tool but not the exact model. Claude wrote most of the mathematics of the general-power results and this paper. Codex wrote most of the Lean proofs for the square case. Claude and, for one component of the weighted-mean audit, Gemini wrote the Lean proofs for real powers. Models from all three families were used as adversarial reviewers of arguments or text that they had not written.

\paragraph{Review.} No human specialist has reviewed this work. AI review found and corrected errors during the project, but it is not a substitute for expert judgment. The formal verification covers the statements listed in Section~\ref{sec:formal} and nothing else. Corrections are welcome.

\paragraph{Code.} The Lean development, build instructions and a guide for reviewers are at \url{https://github.com/mirabellivince/price-of-small-bias}.


\begin{thebibliography}{99}\small
\bibitem{block} A.~Block and Y.~Polyanskiy. The sample complexity of approximate rejection sampling with applications to smoothed online learning. arXiv:2302.04658v3, 2024 (first version 2023).
\bibitem{brown} L.~D.~Brown and L.~Gajek. Information inequalities for the Bayes risk. \emph{Ann. Statist.} 18(4):1578--1594, 1990.
\bibitem{buhrman} H.~Buhrman and R.~de~Wolf. Complexity measures and decision tree complexity: a survey. \emph{Theoret. Comput. Sci.} 288(1):21--43, 2002.
\bibitem{degroot} M.~H.~DeGroot. Unbiased sequential estimation for binomial populations. \emph{Ann. Math. Statist.} 30(1):80--101, 1959.
\bibitem{lean4} L.~de~Moura and S.~Ullrich. The Lean 4 theorem prover and programming language. In \emph{Automated Deduction -- CADE 28}, pages 625--635, 2021.
\bibitem{dewasurendra} P.~Dewasurendra. The price of an unknown normalizing constant in importance sampling. Online manuscript, 3 January 2027. \url{https://github.com/andotheror/self-normalized-importance-sampling-minimax}.
\bibitem{gmsen} M.~Ghosh, N.~Mukhopadhyay and P.~K.~Sen. \emph{Sequential Estimation}. Wiley, 1997.
\bibitem{gms} M.~A.~Girshick, F.~Mosteller and L.~J.~Savage. Unbiased estimates for certain binomial sampling problems with applications. \emph{Ann. Math. Statist.} 17(1):13--23, 1946.
\bibitem{goncalves} F.~B.~Gon\c{c}alves, K.~{\L}atuszy\'nski and G.~O.~Roberts. Barker's algorithm for Bayesian inference with intractable likelihoods. \emph{Braz. J. Probab. Stat.} 31(4):732--745, 2017.
\bibitem{hoeffding} W.~Hoeffding. Lower bounds for the expected sample size and the average risk of a sequential procedure. \emph{Ann. Math. Statist.} 31(2):352--368, 1960.
\bibitem{horvitz} D.~G.~Horvitz and D.~J.~Thompson. A generalization of sampling without replacement from a finite universe. \emph{J. Amer. Statist. Assoc.} 47(260):663--685, 1952.
\bibitem{huber} M.~Huber. Nearly optimal Bernoulli factories for linear functions. \emph{Combin. Probab. Comput.} 25(4):577--591, 2016.
\bibitem{kato} E.~Kato. Fixed-sample approximation, stopping tails, and truncation in Bernoulli factories. hexagon:2701.01977v1, 2027. \url{https://hexagonmath.org/2701.01977v1}.
\bibitem{kaufmann} E.~Kaufmann, O.~Capp\'e and A.~Garivier. On the complexity of best-arm identification in multi-armed bandit models. \emph{J. Mach. Learn. Res.} 17, 2016.
\bibitem{keane} M.~S.~Keane and G.~L.~O'Brien. A Bernoulli factory. \emph{ACM Trans. Model. Comput. Simul.} 4(2):213--219, 1994.
\bibitem{koskela} J.~Koskela, T.~Karvonen, K.~{\L}atuszy\'nski and D.~Span\`o. A debiased Bernoulli factory and unbiased estimation of a probability. arXiv:2510.01941v2, 2026.
\bibitem{latuszynski} K.~{\L}atuszy\'nski, I.~Kosmidis, O.~Papaspiliopoulos and G.~O.~Roberts. Simulating events of unknown probabilities via reverse time martingales. \emph{Random Structures Algorithms} 38(4):441--452, 2011.
\bibitem{mathlib} The mathlib Community. The Lean mathematical library. In \emph{Proc. 9th ACM SIGPLAN Conf. on Certified Programs and Proofs}, pages 367--381, 2020.
\bibitem{mendo} L.~Mendo. An asymptotically optimal Bernoulli factory for certain functions that can be expressed as power series. \emph{Stochastic Process. Appl.} 129(11):4366--4384, 2019.
\bibitem{nacu} \c{S}.~Nacu and Y.~Peres. Fast simulation of new coins from old. \emph{Ann. Appl. Probab.} 15(1A):93--115, 2005.
\bibitem{shin} S.~Shin, J.~Pang and K.-S.~Jun. Uniform Race: parameter-free approximate rejection sampling. arXiv:2609.34639v2, 2026.
\bibitem{simons} G.~Simons. Sequential estimators and the Cram\'er--Rao lower bound. \emph{J. Statist. Plann. Inference} 4(1):67--74, 1980.
\bibitem{wolfowitz} J.~Wolfowitz. The efficiency of sequential estimates and Wald's equation for sequential processes. \emph{Ann. Math. Statist.} 18(2):215--230, 1947.
\bibitem{yao} A.~C.-C.~Yao. Probabilistic computations: toward a unified measure of complexity. In \emph{Proc. 18th Annual Symposium on Foundations of Computer Science}, pages 222--227, 1977.
\bibitem{zhang} J.~Zhang. The round complexity of exact sampling with interval weights. arXiv:2612.22215, 2026.
\end{thebibliography}
\end{document}